\documentclass[11pt]{article}
\ifdefined\pdfmapfile\pdfmapfile{+pazo.map}\fi
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=0.94in,right=0.94in,top=0.98in,bottom=0.94in,headheight=22pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,mathpazo,microtype,booktabs,tabularx,xcolor,tikz,fancyhdr,enumitem}
\usepackage[scaled=0.91]{helvet}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{192D42}
\definecolor{teal}{HTML}{00675F}
\definecolor{warm}{HTML}{945221}
\definecolor{grey}{HTML}{495D6B}
\definecolor{rulec}{HTML}{B0C8C6}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdftitle={Bipartite Node Kayles and Impartial Hex},pdfauthor={Mark Steere (with AI assistance)}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulec}\leaders\hrule height .6pt\hfill}}
\newcommand{\running}{Results}
\setlist[itemize]{leftmargin=1.5em,topsep=2pt,itemsep=3pt,parsep=0pt,label=\textcolor{teal}{\textbullet}}

\newcommand{\page}[3]{\clearpage\renewcommand{\running}{#1}\pdfbookmark[1]{#3}{part#2}{\sffamily\bfseries\fontsize{19}{22}\selectfont\color{ink}\textcolor{teal}{#2}\quad #3\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\vspace{5pt}{\sffamily\bfseries\large\color{teal}#1\par}\nopagebreak}
\newcommand{\lbl}[1]{{\sffamily\bfseries\color{teal}#1}\enspace}
\newcommand{\prf}{\textit{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\textcolor{teal}{$\square$}}
\newcommand{\captiontext}[2]{{\small\color{grey}\textbf{Figure #1.} #2\par}}
\newcommand{\sg}{\operatorname{sg}}
\newcommand{\mex}{\operatorname{mex}}

\newcommand{\F}{\mathcal F}
\newcommand{\C}{\mathcal C}

\newcommand{\avoid}{\textsc{Avoid True}}
\newcommand{\hd}[1]{\textcolor{grey}{\sffamily\bfseries\small #1}}
\tikzset{lt/.style={circle,draw=teal,fill=teal!6,minimum size=7.8mm,inner sep=1pt,thick},rt/.style={rectangle,draw=warm,fill=warm!6,minimum size=7.3mm,inner sep=1pt,thick},term/.style={circle,draw=ink,fill=ink,text=white,minimum size=8mm,inner sep=1pt},ed/.style={draw=grey,line width=.78pt},crossing/.style={draw=warm,line width=1.1pt}}
\begin{document}
\color{ink}
\pdfbookmark[0]{Bipartite Node Kayles and Impartial Hex}{top}
{\sffamily\bfseries\fontsize{23.2}{27}\selectfont Bipartite Node Kayles and Impartial Hex\par}
{\large\sffamily\color{teal}PSPACE-completeness and sharp diameter bounds\par}
\vspace{2pt}
{\large Mark Steere \enspace{\normalsize (with AI assistance)}\par}
\vspace{6pt}
\textbf{Abstract.} We prove that deciding the winner of impartial Node Kayles is PSPACE-complete on bipartite graphs. We give a direct reduction from Avoid True on positive CNF formulas. The reduction also yields hardness on connected graphs of diameter three with equally large parts. We then prove PSPACE-completeness of Impartial Hex on undirected graphs and on directed acyclic graphs. The undirected games have the following diameter bounds.
\par\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\hd{Game on connected graphs}&\hd{Polynomial time}&\hd{PSPACE-complete}\\\midrule
Bipartite Node Kayles & Diameter $\le 2$ & Diameter $3$\\
Bipartite Impartial Hex & Diameter $\le 3$ & Diameter $4$\\
General undirected Impartial Hex & Diameter $\le 2$ & Diameter $3$\\
\bottomrule
\end{tabular*}
\par\smallskip
For directed Impartial Hex, all source-to-sink paths in the hard instances have four edges. For paths of at most three edges, a common-neighbor test followed if necessary by a parity test decides the winner. The reductions apply to graph versions of Hex without any board geometry.
\sub{Two questions of Schaefer}
Schaefer [1, p.~222] listed bipartite Node Kayles and Impartial Hex as Open Questions 3 and 4. He observed that hardness of the first implies hardness of both versions of the second. Duch\^ene [2, p.~56] recorded the same connection in 2015. In the impartial game either player may use either part of the graph. In Schaefer's \emph{Bigraph Node Kayles} [1, Theorem 3.4] each player has a designated part. This distinction also applies when the parts have equal size.
\sub{Method and contribution}
The proof adapts Hashimoto's reduction for the two-level poset game [3, Lemmas 7--9, 12]. We use his clause duplication, his method of filling the four smallest option values, and his cancellation of a shift by four. His proof uses a parity formula of Fenner, Gurjar, Korwar and Thierauf [4] for a class of poset games.

The obstacle is that selecting an upper element of a two-level poset deletes only itself, whereas playing a clause vertex in Node Kayles can delete many variables. We construct a bipartite graph that controls these extra deletions. Lemma 1 gives the parity calculation for this graph. Lemma 4 gives its exact value even when the surviving clauses no longer come in identical pairs. The remaining sections prove the graph restrictions and the Hex reductions.

\sub{Complexity convention}
All graphs are finite, simple and given explicitly. Reductions are polynomial-time many-one reductions. Both games belong to PSPACE. Each play uses at most one move per vertex. Depth-first evaluation stores a polynomial number of bits per level, and a graph search tests whether a Hex path is complete.

\page{Construction}{1}{From a formula to a bipartite graph}
\lbl{Node Kayles.} Either player may select any remaining vertex. A move deletes the selected vertex and all its neighbors. A player unable to move loses. Equivalently, the players build an independent set one vertex at a time, and the last player to move wins.

\lbl{Source game.} Let $\F$ be a nonempty list of nonempty clauses, each a set of variables. A clause survives if it contains no selected variable. In \avoid, players select unused variables. Each legal move must leave at least one surviving clause. A player without a legal move loses.

Schaefer [1, Game $9'$ on p.~189, Theorem 3.10 on p.~216 and Appendix on p.~223] proves PSPACE-hardness in the convention where the first player to hit every clause loses immediately. Removing those losing choices preserves the winner. Selecting all variables would hit every clause, so play cannot otherwise run out of variables. See also Hashimoto [3, \S2.3].

\sub{The graph $M(m,\C)$}
Let $m$ count the remaining variables and let $\C=(C_1,\ldots,C_k)$ be the current clause list. Keep variables even if they occur in no surviving clause. Repeated clauses have distinct indices. The induction permits $k=0$. Write $2\F$ for the list with two copies of each input clause.

\begin{minipage}[c]{.455\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[lt] (x) at (0,2.95) {$x_i$};
\node[rt] (w) at (0,1.46) {$w_i$};
\node[lt] (b) at (1.37,0) {$B$};
\node[lt] (a) at (4.47,0) {$A$};
\node[rt] (y) at (3.37,1.46) {$y_j$};
\node[lt] (z) at (2.45,2.95) {$z_{j1}$};
\node[lt] (t) at (4.47,2.95) {$z_{j2}$};
\draw[ed] (x)--(w)--(b)--(y)--(a) (z)--(y)--(t);
\draw[crossing,dashed] (x)--(y);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\hd{All edges, specified from the right}
\begin{align*}
N(w_i)&=\{x_i,B\},\\
N(y_j)&=\{A,B,z_{j1},z_{j2}\}\\[-2pt]
&\qquad{}\cup \{x_i:i\in C_j\}.
\end{align*}
There is one pair $A,B$ for the whole graph. Each $y_j$ has its own two leaves.
\end{minipage}\par\smallskip
\captiontext{1}{One variable and one clause. The dashed edge occurs exactly when $i\in C_j$. Circles form the left part and squares the right part.}
The parts have sizes $m+2k+2$ and $m+k$. The graph has $2m+3k+2$ vertices and $2m+4k+\sum_j |C_j|$ edges. A move at $x_i$ deletes $w_i$ and precisely the clause vertices hit by $i$. Each deleted clause vertex leaves two isolated vertices.

\sub{How the extra moves are controlled}
For a finite impartial normal-play position $\Pi$, write $\sg(\Pi)$ for its Grundy value, the least nonnegative integer missing from the values of its options. Denote this operation by $\mex$. A position is losing for the next player exactly when its value is zero. By the Sprague--Grundy theorem, disjoint games combine by bitwise exclusive-or $\oplus$. In particular, pairs of isolated vertices cancel.

At positions representing the source game, every other move must have a known effect. We will show that the moves outside the simulation supply precisely the values $0,1,2,3$. The legal options can then reproduce the source game with every value increased by four.

For example, if the simulated options have values $0,2$, their mex is $1$. The enlarged set $\{0,1,2,3,4,6\}$ has mex $5$. The same calculation works for any set of option values.

\page{Grundy values}{2}{Three auxiliary values}
Throughout Sections 2 and 3 write $\beta=m\bmod 2$ and $\gamma=k\bmod 2$. In the first two lemmas a clause may have no remaining variable neighbors. Such clauses arise when a move deletes a variable without deleting the clauses containing it.

\sub{Removing both extra vertices}
\lbl{Lemma 1.} Let $D$ be $M$ without $A,B$. Allow any subset of the $x_i$ to be absent, retaining their $w_i$. Count all $m$ of the $w_i$, including those now isolated. Then
\[
\sg(D)=\beta\oplus 2\gamma.
\]
\prf Induct on the number of vertices, starting with the empty graph. Regard each $w_i$ and its $x_i$, if present, as one unit. The incidences between present $x_i$ and $y_j$ are arbitrary. Disregard pairs of isolated leaves from deleted clauses.

\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
\hd{Move}&\hd{Effect on the proposed value}\\\midrule
$w_i$ & Removes a unit. Only the low bit changes.\\
$x_i$ & Removes a unit and some clauses. The low bit always changes.\\
$y_j$ & Removes one clause and possibly some $x_i$. All $w_i$ remain, so only the bit of weight two changes.\\
$z_{j\ell}$ & Removes a clause and leaves its other leaf isolated. Both bits change.\\
\bottomrule
\end{tabularx}

By induction no option has the proposed value. If $\gamma=1$, the last two moves supply $0$ and $1$ in some order. If $\beta=1$, a $w_i$ move supplies the value one less than the target. Together these give every smaller nonnegative value in all four cases.\done

Allowing missing $x_i$ is needed for the $y_j$ row. If a clause vertex deletes every variable it sees, none of the corresponding $w_i$ is deleted. Counting the surviving $x_i$ instead can give the wrong parity.

\sub{Keeping only $A$}
\lbl{Lemma 2.} Let $T$ be $M$ without $B$, with every $x_i$ present. Then $\sg(T)=\beta\oplus1$.

\prf Induct on $m+k$. Playing $A$ leaves $m$ disjoint edges and pairs of isolated leaves, of total value $\beta$. Playing $y_j$ deletes $A$ and leaves a graph of Lemma 1 with $k-1$ clauses, of value $\beta\oplus 2(1-\gamma)$.

A move at $w_i$ or $x_i$ removes a unit and gives $\beta$ by induction. Some clauses may become empty after a $w_i$ move. A leaf move removes a clause, leaving one isolated leaf, and gives $(\beta\oplus1)\oplus1=\beta$. Thus $\beta$ occurs and $\beta\oplus1$ is absent. This gives the claimed mex, including the base case with only $A$ present.\done

\sub{The subdivided star}
\lbl{Lemma 3.} Let $S_m$ consist of the paths $B w_i x_i$ sharing $B$. Then $\sg(S_0)=1$ and $\sg(S_m)=\beta\oplus3$ for $m\ge1$.

\prf For $m\ge1$, playing $B$, $w_i$ or $x_i$ gives respectively $\beta$, $\beta\oplus1$ or $\sg(S_{m-1})$. For $m=1$ the mex is $2$. For $m\ge2$ the preceding star has value $\beta\oplus2$ by induction. Taking the mex gives $\beta\oplus3$.\done

\page{Grundy values}{3}{The formula graph and the winner}
Restore both $A,B$, with all $x_i$ present and each clause nonempty. For positive even $k$, define $H$ to allow a variable move exactly when the number of surviving clauses remains positive and even. Write $\eta=\sg(H)$. This auxiliary game handles clause lists in which a leaf move may have removed a single copy.

\lbl{Lemma 4.} For $V(m,\C)=\sg(M(m,\C))$ we have
\[
 V(m,\C)=\begin{cases}
 0&m=0\quad(\text{hence } k=0),\\
 \beta\oplus2&m\ge1\ \text{and either } k=0\ \text{or } k\text{ is odd},\\
 4+\eta&k>0\ \text{and } k\text{ is even}.
 \end{cases}
\]
\prf Induct on $m+k$. When $m=0$, two isolated vertices remain. Otherwise let $\C_{\bar i}$ omit every clause containing $i$, and let $\C_{-j}$ omit only clause $j$. The following table covers every available move.

\begin{tabularx}{\linewidth}{@{}lll@{\hspace{0pt}}X@{}}
\toprule
\hd{Move}&\hd{Value left}&\multicolumn{2}{l}{\hd{Reason}}\\\midrule
$A$ & $\beta\oplus3$ && $S_m$ and pairs of leaves.\\
$B$ & $\beta\oplus1$ && Isolated $A$ and $x_i$, plus leaf pairs.\\
$w_i$ & $\beta$ && $T$ with $m-1$ units, by Lemma 2.\\
$y_j$ & $\beta\oplus 2(1-\gamma)$ && $D$ with $k-1$ clauses and all $m$ units.\\
$z_{j\ell}$ & $V(m,\C_{-j})\oplus1$ && The other leaf becomes isolated.\\
$x_i$ & $V(m-1,\C_{\bar i})$ && Hit clauses leave isolated pairs.\\
\bottomrule
\end{tabularx}

\textit{Zero or odd $k$.} The first three rows supply all values below four except $\beta\oplus2$. When present, $y_j$ gives $\beta$. A leaf move gives $\beta\oplus3$ if $k=1$, and at least four otherwise. Toggling the low bit preserves this lower bound. A variable move gives $\beta\oplus3$, a value at least four, or zero when $m=1$. None equals the missing value.

\textit{Positive even $k$.} The first four rows supply $0,1,2,3$. Leaf moves leave an odd clause count, hence give values below four. Variable moves outside $H$ also give values below four. Each move in $H$ gives $4+\eta'$ by induction, where $\eta'$ is the child value. Therefore
\[
 V(m,\C)=\mex\bigl(\{0,1,2,3\}\cup\{4+\sg(H'):H\to H'\}\bigr)=4+\eta .
\]
This is ordinary addition, including when $H$ has no moves.\done

\sub{Recovering the winner and balancing the parts}
For $\F$ with $c$ clauses, $H$ on $2\F$ is exactly \avoid\ on $\F$ because variables always hit both copies together. Set $\alpha=\sg(\mathrm{AvoidTrue}(\F))$. For $q\ge1$, let $Q(q,c)$ be $M$ with $q$ variables and $2c$ copies of the full clause. Its $H$ has no move, so $\sg(Q(q,c))=4$. Thus
\[
 G=M(m,2\F)\sqcup Q(q,c),\qquad \sg(G)=(4+\alpha)\oplus4=0\iff\alpha=0 .
\]
Choose $q=1$ for odd $m$ and $q=2$ for even $m$. Reverse the parts of $Q$ in the union. Both parts now have size $m+q+6c+2$, which is even. The construction has linear size and no isolates. For winner preservation alone the constant graph $Q(1,1)$ would suffice.

\page{Node Kayles}{4}{Connected graphs of diameter three}
\lbl{Theorem 1.} Impartial Node Kayles is PSPACE-complete on connected bipartite graphs of diameter three with equally large parts. For connected bipartite graphs of diameter at most two, deciding the winner is polynomial-time solvable.

\sub{Three copies and matched pairs of new vertices}
Take any nonempty bipartite graph $G$ without isolates. Make three disjoint copies, reversing the sides in the third. Call their union $J$, with sides $L,R$. For an integer $p\ge1$, add $p$ left hubs $u_i$ and $p$ right hubs $v_i$. Each $u_i$ sees all of $R$ and each $v_i$ sees all of $L$. Join $u_i$ to $v_j$ exactly when $i\ne j$. Write $W_p(G)$ for the resulting graph.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i/\x/\l/\r in {1/0/L_G/R_G,2/3/L_G/R_G,3/6/R_G/L_G}{
\fill[teal!9] (\x-.68,0) rectangle (\x+.68,1.55);
\node[draw=teal,fill=white,rounded corners=3pt,minimum width=1.85cm,minimum height=.57cm] (l\i) at (\x,1.55) {$\l$};
\node[draw=warm,fill=white,minimum width=1.85cm,minimum height=.57cm] (r\i) at (\x,0) {$\r$};
\node[font=\footnotesize\sffamily,text=grey] at (\x,.775) {copy \i};}
\node[rt] (v) at (3,2.83) {$v_1$};
\node[lt] (u) at (3,-1.28) {$u_1$};
\foreach \i in {1,2,3}{\draw[ed] (v)--(l\i.north) (u)--(r\i.south);}
\node[left=6mm of l1] {$L$};
\node[left=6mm of r1] {$R$};
\end{tikzpicture}
\end{center}
\captiontext{2}{One hub pair. Each band represents the original edges within one copy. A line to a box denotes adjacency to every vertex of that box. The two hubs are nonadjacent.}

\lbl{Lemma 5 (parity criterion).} The next player wins on $W_p(G)$ exactly when the next player wins on $G$ and at least one of $|L|+p$ and $|R|+p$ is odd.

\prf A hub opening loses to its mate, which clears the board. If $G$ is losing, answer any original move at the corresponding vertex of a copy with opposite orientation. Both hub groups disappear. The two identical followers cancel, and the untouched copy has value zero.

If both enlarged sides are even, answer any original opening with a hub on the same side. Exactly the other vertices of that side remain, all isolated and even in number.

Conversely, suppose $G$ is winning and an enlarged side has odd size $\sigma$. Choose the copy orientation that puts a winning opening of $G$ on this side. The original vertices now have value zero, since the two untouched copies cancel. Only hubs on the opening side survive.
\begin{itemize}
\item An opposite-side reply deletes the remaining hubs and changes the original value from zero to a nonzero value.
\item A hub reply leaves $\sigma-2$ isolated vertices, an odd number, for the opener.
\item After an original reply on the opening side, the opener plays a hub, leaving $\sigma-3$ isolated vertices, an even number, for the opponent.
\end{itemize}
These exhaust all replies.\done

\page{Diameter and distance}{5}{From Node Kayles to Impartial Hex}
\lbl{Completion of Theorem 1.} Any two old vertices on one side of $W_p(G)$ share a hub neighbor. Two hubs on one side share old neighbors. An old vertex and a hub on the same side share an old neighbor because $G$ has no isolates. Thus same-side distances are at most two. Opposite-side distances are at most three, attained by every $u_i,v_i$.

Use the balanced $G$ of Section 3. Both sides of $J$ have the same even size. Taking $p=1$ preserves the winner by Lemma 5 and gives equal parts. Any odd $p$ works here. An even $p$ forces a second-player win for this input family.

A connected bipartite graph with an edge and diameter at most two is complete bipartite. An opening leaves precisely the other vertices of its own part. Thus the first player wins exactly when some part has odd size. A single vertex is an immediate win.\done

\sub{The graph game}
In Impartial Hex the terminals $s,t$ are distinct, fixed and unplayable. We require a path from $s$ to $t$ and exclude a direct edge from $s$ to $t$. All other vertices start unmarked. Both players use the same color. A move marks one unused vertex. Whoever first completes a path with all its internal vertices marked wins. Directed paths must respect orientation. This is Schaefer's graph game [1, pp.~185--186, 222].

\lbl{Theorem 2.} Impartial Hex is PSPACE-complete on bipartite graphs of diameter four and on directed acyclic graphs in which every $s$--$t$ path has four edges. It is polynomial-time solvable on bipartite graphs of diameter at most three and on digraphs in which all $s$--$t$ paths have at most three edges.

\sub{Five layers}
Take a nonempty bipartite Node Kayles graph $(L,R;E)$ without isolates, such as $G$ from Section 3. Add a set $P$ of an even number of playable vertices, at least two, called gates. Join $s$ to $P$, join $P$ completely to $L$, keep $E$ and join $R$ to $t$. In the directed version orient every edge toward the next layer.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,arr/.style={ed,-{Stealth[length=1.7mm]}},input/.style={crossing,-{Stealth[length=1.7mm]}}]
\node[term] (s) at (0,0) {$s$};
\node[term] (t) at (11.3,0) {$t$};
\node[rt] (p1) at (2.35,.78) {$g_1$};
\node[rt] (p2) at (2.35,-.78) {$g_2$};
\foreach \i/\y in {1/1.23,2/0,3/-1.23}{
\node[lt] (l\i) at (5.25,\y) {$a_{\i}$};
\node[rt] (r\i) at (8.55,\y) {$b_{\i}$};
\draw[arr] (r\i)--(t);
\draw[input] (l\i)--(r\i);}
\foreach \i in {1,2}{\draw[arr] (s)--(p\i);
\foreach \j in {1,2,3}{\draw[arr] (p\i)--(l\j);}}
\draw[input] (l1)--(r2) (l3)--(r2);
\foreach \x/\txt in {2.35/P,5.25/L,8.55/R}{\node[text=teal] at (\x,1.99) {$\txt$};}
\node[text=warm] at (6.9,1.99) {$E$};
\end{tikzpicture}
\end{center}
\captiontext{3}{Two gates. The original edges are brown. Ignore the arrows for undirected play. The bipartition is $\{s,t\}\cup L$ and $P\cup R$.}

A connection exists exactly when a gate and both endpoints of some edge of $E$ are marked. Every path crosses each layer boundary, and the three indicated marks suffice.

\page{Impartial Hex}{6}{Winning strategies and the short-path cases}
\lbl{Proof of Theorem 2.} Suppose no gate is marked and the original marks form an independent set $I$. Completing an edge loses to the opponent's gate move. If $I$ is nonempty, marking a gate loses to a neighbor of a vertex in $I$. Such a neighbor exists and is unmarked.

If the opener takes a gate, the second player takes another. As long as the opener keeps taking gates, the second player can answer in pairs. The opener must eventually mark an original vertex, and the second player wins by marking one of its neighbors.

All other choices extend $I$ independently. At a maximal independent set every choice loses. Induction on the number of unused original vertices gives the Node Kayles winner. For any odd number of gates, the opener wins by taking a gate and answering every gate move with another. The opponent must be the first to touch the original graph and loses to a neighbor.

In the digraph every $s$--$t$ path has length four. In the undirected graph each vertex lies on some four-edge $s$--$t$ path. Two vertices in layers $i,j$ numbered from zero have distance at most $\min(i+j,8-i-j)\le4$ via a terminal. The terminals attain four. With two gates and the balanced input of Section 3, this construction also has equally large parts.

\sub{One parity test for both easy cases}
\lbl{Lemma 6 (pair rule).} Suppose every $s$--$t$ path contains at least two vertices of a set $U$ of playable vertices. Suppose also that each vertex of $U$ has another vertex in $U$ with which it forms the two internal vertices of a length-three $s$--$t$ path. Then the first player wins exactly when the number of playable vertices outside $U$ is odd.

\prf While $U$ is untouched, outside moves are safe. The first move in $U$ cannot win, and the opponent wins by marking a partner. Exhausting the outside moves therefore gives the stated parity.\done

Meeting every path just once need not suffice. Take the union of the paths $s,u,v,t$ and $s,u,x,y,t$, with $U=\{u,v\}$. The first player wins by marking $x$. A reply at $u$ or $v$ loses to its partner, and a reply at $y$ loses to $u$, even though there are two outside vertices.

For bipartite graphs, terminal distance two gives an immediate win. At distance three, let $U=N(s)\cup N(t)$. These neighborhoods are disjoint and every path uses both. Each $a\in N(s)$ is in the same part as $t$, so its distance to $t$ is positive, even and at most three, hence two. This supplies its partner. The same argument applies to $N(t)$.

For digraphs, first check for a two-edge path. Otherwise take $U$ to be the union of the internal pairs on all three-edge paths. This gives the polynomial case, even with directed cycles. To test the length restriction itself, enumerate simple four-edge prefixes from $s$ avoiding $t$ before their last vertex. Test whether the last vertex can reach $t$ after deleting its four predecessors, allowing a zero-edge suffix.\done

\sub{Without the bipartite restriction}
\lbl{Theorem 3.} Undirected Impartial Hex is PSPACE-complete at diameter three. At diameter at most two the first player wins by marking a common neighbor.

\prf Use one gate $g_1$ in Figure 3 and add a vertex $\xi$ adjacent to $g_1,t$. A marked connection exists precisely when $g_1$ is marked and either $\xi$ is marked or an original edge is completed. This implements Schaefer's formula [1, Corollary 3.3]. Each of $g_1,\xi$ loses to the other, and completing an edge loses to $g_1$. The independent-set induction applies. Vertices in $L$ reach $t$ in two steps and those in $R$ reach $g_1$ in two, since there are no isolates. All distances are at most three, attained by $s,t$.\done

\clearpage
\renewcommand{\running}{References and verification}
\pdfbookmark[1]{References and verification}{references}
{\sffamily\bfseries\fontsize{19}{22}\selectfont References and verification\par}
\sub{References}
\begin{list}{}{\setlength{\leftmargin}{2.1em}\setlength{\labelwidth}{1.7em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{6pt}\setlength{\parsep}{0pt}}
\item[{[1]}] Thomas J. Schaefer. On the complexity of some two-person perfect-information games. \emph{Journal of Computer and System Sciences} \textbf{16}(2), 185--225, 1978. \href{https://doi.org/10.1016/0022-0000(78)90045-4}{doi:10.1016/0022-0000(78)90045-4}.
\item[{[2]}] \'Eric Duch\^ene. \emph{Graphes et jeux combinatoires}. Habilitation \`a diriger des recherches, Universit\'e Claude Bernard Lyon 1, 2015, p.~56. \href{https://hal.science/tel-01196652}{HAL tel-01196652}.
\item[{[3]}] Kengo Hashimoto. The Two-Level Poset Game is PSPACE-Complete. Preprint, 2026. \mbox{\href{https://arxiv.org/abs/2610.19558v1}{arXiv:2610.19558v1}}. See Proposition 4 and Lemmas 7--9 and 12.
\item[{[4]}] Stephen A. Fenner, Rohit Gurjar, Arpita Korwar and Thomas Thierauf. On Two-Level Poset Games. \emph{Electronic Colloquium on Computational Complexity} \textbf{20}, 2013. \href{https://eccc.weizmann.ac.il/report/2013/019/}{Report TR13-019}.
\end{list}

\sub{Computational checks of this revision}
The accompanying programs compare the constructions with direct evaluation on small inputs. The proofs above do not depend on these computations.

\begin{tabularx}{\linewidth}{@{}Xr@{}}
\toprule
\hd{Comparison}&\hd{Cases}\\\midrule
Balanced formula graphs against the predicted Grundy value & 956\\
Three-copy graphs against the parity criterion, $p=1,2,3$ & 981\\
Five-layer graphs with two or four gates, directed and undirected\strut & 1,308\\
\bottomrule
\end{tabularx}

All comparisons agreed. Counts refer to comparisons, and the input sets overlap. The parity tests cover both preservation and reversal of first-player wins. The five-layer tests use two or four gates.

\sub{Relationship to the companion paper}
The companion paper, \emph{Node Kayles and Impartial Hex on highly connected graphs}, studies high vertex connectivity and algorithms parameterized by the deficit in minimum degree. It uses the constructions above. No result in the present paper relies on the companion paper.

\sub{Authorship and scope of review}
Astra generated the proof. Claude independently checked the 13 December draft, the combined 18 December revision and the separate main paper of 18 December 2026. The two-vertex hypothesis of Lemma 6 is Astra's correction to an earlier suggestion by Claude. The present revision changes notation and updates this statement.

Earlier Lean checks cover parts of the Grundy calculation and the two-gate strategy under explicit hypotheses. Full formal verification remains open.
\end{document}